\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,bm,booktabs,tabularx}

\usepackage[authoryear,round]{natbib}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdftitle={Worst cost ratio and sharp price of anarchy for atomic splittable routing on parallel links with two cost types and common shifted-power latency (1+x) to the power m},
  pdfauthor={Yiheng Fang}
}
\newtheorem{theorem}{Theorem}
\newcommand{\PoA}{\operatorname{PoA}}

\title{Worst cost ratio and sharp price of anarchy for atomic splittable routing on parallel links with two cost types and common shifted-power latency \texorpdfstring{$(1+x)^m$}{(1+x) to the power m}}
\author{Yiheng Fang\\[4pt]\small New York University\\[-1pt]\small \texttt{yf2617@nyu.edu}}
\date{November 2026}

\begin{document}
\maketitle

\begin{abstract}
\selectfont
When users independently split traffic over parallel links, the greatest loss relative to coordinated routing can occur at an intermediate cost asymmetry. We identify the unique worst cost ratio in atomic splittable routing with two cost types and common shifted-power latency $(1+x)^m$, for all integer user counts, link counts, and degrees at least two. Worst-demand inefficiency with one cheap link is strictly unimodal in the cheap-to-expensive cost ratio. The sharp price of anarchy is attained with equal demands at the equilibrium threshold for expensive links. Its exact value is $1/(1-S_*)$, where $S_*$ is the normalized saving at the unique zero of a strictly decreasing profile derivative. Certified bisection locates that zero. The proof establishes strict concavity of the logarithm of the optimized saving in a logarithmic demand coordinate.
\end{abstract}

\vspace{4pt}

\nocite{agrawal-diamond-boyd,brun-doncel,brun-prabhu}

\section{Introduction}\label{sec:intro}

A user who splits traffic over parallel links trades off the extra congestion
on a low-cost link against the higher latency of its alternatives. Coordination
changes that trade-off because it accounts for the delay each unit of flow
imposes on other users. The price of anarchy bounds the resulting loss across
all traffic profiles and network configurations in a given class. Identifying
the cost asymmetry that produces the greatest loss completes this benchmark
and gives a network on which the bound is attained.

For two link types with proportional latency functions, Brun and Doncel
\citep{brun-doncel} show that worst-case traffic occurs at equal demands and
at the total demand where the expensive links are about to enter the Nash
equilibrium. They also show that it suffices to consider one cheap link.
Their Section~5 asks which cost ratio gives the largest inefficiency for
the shifted-power family. Theorem~\ref{thm:main} gives a unique ratio, strict
monotonicity on both sides of it, and an exact root formula for the sharp
price of anarchy. The proof normalizes the saving from coordinated routing by
the threshold equilibrium cost. The log-log difference rule of Agrawal et
al.~\citep[Section~2.3]{agrawal-diamond-boyd} then yields a curvature argument
that preserves strictness after optimizing the coordinated split.

\section{Model and main result}\label{sec:model}

Fix integers $K,N,m\ge 2$. Each of $K$ users routes a demand $\lambda_i\ge 0$
over $N$ parallel links, with flows $x_{ij}\ge 0$ and
$\sum_j x_{ij}=\lambda_i$. The total demand is $x=\sum_i\lambda_i>0$ and
the aggregate link load is $y_j=\sum_i x_{ij}$. There are $n_1$ cheap links
and $n_2=N-n_1$ expensive links, with both counts positive. A link of type
$k$ has coefficient $c_k$, where $0<c_1<c_2$, and latency
$c_k(1+y_j)^m$. Write $c(j)$ for the coefficient of link $j$. At a Nash
equilibrium, each user minimizes $\sum_j x_{ij}c(j)(1+y_j)^m$ over its
own feasible flows with the other users' flows fixed. We use the unique
equilibrium in this parallel-link model \citep[Section~2.1]{brun-doncel}.
Users with zero demand have zero flow and can be omitted for uniqueness.
The social optimum minimizes $\sum_j c(j)y_j(1+y_j)^m$ over nonnegative
loads totaling $x$.
Let $I_K(\alpha,\gamma)$ be the supremum of Nash equilibrium cost divided by
optimal cost over demand vectors, where $\alpha=n_1/n_2$ and
$\gamma=c_1/c_2$. The price of anarchy $\PoA_m(K,N)$ is the supremum of this ratio over
the admissible configurations with $N$ links.

Set $B=N-1$ and $a=m/K$. For $0<q<1$ and $0\le r\le 1-q$ define
\begin{align}
 A(r)&=1-(1-r)^m,\qquad
 C(q,r)=\left(1+\frac{r}{Bq}\right)^m,\nonumber\\
 S(q,r)&=A(r)\left(1-\frac{r}{1-q}\right)
          -arC(q,r)-\frac{r}{1-q}\bigl(C(q,r)-1\bigr).
 \label{eq:saving}
\end{align}

\begin{theorem}\label{thm:main}
For every $q\in(0,1)$, there is a unique $r(q)\in(0,1-q)$ with
$S_r(q,r(q))=0$, and $0<S(q,r(q))<1$. The function
\begin{equation}
 G(q)=\frac{qS_q(q,r(q))}{S(q,r(q))}
 \label{eq:outer}
\end{equation}
is continuous and strictly decreasing. Let $q_*$ be its unique zero and
set $r_*=r(q_*)$. Then
\begin{equation}
 \gamma_*=\frac{q_*^m}{1+a(1-q_*)},
 \qquad
 \PoA_m(K,N)=\frac{1}{1-S(q_*,r_*)}.
 \label{eq:main}
\end{equation}
The function $I_K(1/B,\gamma)$ increases strictly up to $\gamma_*$ and
decreases strictly thereafter. Every extremal link configuration has one
cheap link and cost ratio $\gamma_*$. The bound is attained when each user
has demand $(1-q_*)/(Kq_*)$. Certified bisection determines $q_*$ to
arbitrary precision.
\end{theorem}

\section{Proof}\label{sec:proof}

\subsection{Threshold reduction and the inner root}\label{sec:threshold}

At fixed total demand, Brun and Prabhu \citep{brun-prabhu} show
that equal demands maximize the equilibrium cost. Brun and Doncel
\citep[Section~3.1, Eqs.~(8)--(9)]{brun-doncel} use this fact to restrict
the inefficiency calculation to equal demands. The reduction extends to
zero demands by mixing a given demand vector with the equal-demand vector
of the same total and letting the mixing weight tend to zero.
In each game write a user's flows as its demand times a vector of link
shares in the unit simplex. Along a convergent subsequence of equilibrium
shares, the best-response inequalities pass to the limit by continuity
of the costs for every feasible unilateral share vector. Uniqueness of
the resulting equilibrium flows then gives the same upper bound on
equilibrium cost at the limiting demands.

Corollaries~2 and~3 of \cite{brun-doncel}
locate the worst total demand at the symmetric equilibrium threshold
and reduce the outer maximization to one cheap link. The hypotheses of
these results cover $\phi(y)=(1+y)^m$ by their Section~2.3 and Table~1.
At the threshold all equilibrium traffic is on the cheap link.
The equality of the cheap link's user marginal cost and the unused
expensive link's latency gives
\begin{equation}
 \frac{c_2}{c_1}=(1+x)^m t,\qquad t=1+\frac{ax}{1+x},
 \label{eq:threshold}
\end{equation}
as in \citep[Eq.~(13)]{brun-doncel}.

Let $h\in[0,x]$ be the total flow assigned to the expensive links.
For $f(z)=z(1+z)^m$, we have
$f''(z)=m(1+z)^{m-2}[2+(m+1)z]>0$ for $z\ge 0$.
Thus, at fixed $h$, the optimal allocation assigns $h/B$ to each
expensive link by strict convexity. Every such aggregate allocation
is feasible by having each user split its demand in the prescribed
aggregate proportions. Dividing its social cost by $c_1f(x)$ gives
\begin{align}
 R(x,h)&=\frac{f(x-h)+(c_2/c_1)Bf(h/B)}{f(x)}\nonumber\\
       &=\left(1-\frac{h}{x}\right)
        \left(1-\frac{h}{1+x}\right)^m
        +\frac{h}{x}\,t\left(1+\frac{h}{B}\right)^m .
 \label{eq:normalized}
\end{align}
For fixed $x$, strict convexity gives $R_{hh}>0$.
At $h=0$ the derivative is $-m(1-1/K)/(1+x)<0$ by
\eqref{eq:threshold}. At $h=x$ its numerator in the first expression
of \eqref{eq:normalized} is $-1+(c_2/c_1)f'(x/B)>0$, since
$c_2/c_1>1$ and $f'\ge 1$. Therefore $R$ has a unique interior
minimum with value in $(0,1)$, using positivity of the cost and $R(x,0)=1$.

The substitution $q=1/(1+x)$ and $r=h/(1+x)$ gives
$h/x=r/(1-q)$ and $t=1+a(1-q)$. In these coordinates \eqref{eq:saving}
is $1-R(x,h)$. The map $\gamma(q)=q^m/[1+a(1-q)]$ is a strictly
increasing bijection of $(0,1)$ onto $(0,1)$ since the numerator increases,
the denominator decreases, and the endpoint limits are $0$ and $1$.
The inner minimum gives the claimed $r(q)$. Set $M(q)=S(q,r(q))$. Then
\begin{equation}
 I_K(1/B,\gamma(q))=\frac{1}{1-M(q)},\qquad
 M'(q)=S_q(q,r(q)).
 \label{eq:profile}
\end{equation}
Indeed $S_{rr}<0$, so the implicit function theorem gives a smooth
$r(q)$ and the chain rule gives the second identity.

\subsection{Strict concavity of the saving in logarithmic coordinates}
\label{sec:curvature}

Set $u=\log q$, $v=\log r$ and write $S=U-V$, where
\[
 U=A(r)\left(1-\frac{r}{1-q}\right),
 \qquad V=arC+\frac{r}{1-q}(C-1).
\]
The interior domain is $u<0$, $z(u,v)=v-\log(1-e^u)<0$.
It is convex since $z$ is affine in $v$ and strictly convex in $u$.
Both $U,V$ are positive on it. In these coordinates,
\begin{equation}
 \frac{d}{dv}\log A(e^v)=
 \frac{mr(1-r)^{m-1}}{1-(1-r)^m}
 =\frac{m}{\sum_{j=0}^{m-1}(1-r)^{-j}} .
 \label{eq:elasticity}
\end{equation}
The denominator increases strictly with $v$ for $m\ge 2$, so
$\log A(e^v)$ is strictly concave. The function $L(s)=\log(1-e^s)$
for $s<0$ is decreasing and concave, since
$L'(s)=-e^s/(1-e^s)$ and $L''(s)=-e^s/(1-e^s)^2$.
For a convex argument $z$, applying decreasing monotonicity to the
convexity inequality and then applying concavity of $L$ shows that
$L(z)$ is concave. The first inequality is strict if $z$ is strictly
below its chord. Thus $\log U=\log A(e^v)+L(z)$ is strictly
concave along a segment with varying $v$ by \eqref{eq:elasticity},
and along a segment with fixed $v$ and varying $u$ by the strict
convexity of $z$ there.

The binomial expansion expresses $V$ as a positive sum of multiples
of $r^{j+1}q^{-j}$ for $0\le j\le m$ and of
$r^{j+1}q^{-j}/(1-q)$ for $1\le j\le m$. Their logarithms are convex
in $(u,v)$, since $-\log(1-e^u)$ is convex. The logarithm of their
sum is convex as well. Along any line its second derivative is the
weighted mean of the second derivatives of the term logarithms plus
the weighted variance of their first derivatives, with weights
proportional to the terms. Hence $D=\log V-\log U$ is convex, and the
positive saving domain is the convex sublevel region $D<0$. On it,
the log-log difference rule takes the form
\begin{equation}
 \log S=\log U+L(D).
 \label{eq:difference}
\end{equation}
Here $L(D)$ is concave by the composition argument above. The
strict concavity of $\log U$ makes \eqref{eq:difference} strictly
concave in $(u,v)$.

\subsection{The outer root and attainment}\label{sec:attainment}

For distinct $u_1,u_2<0$, interpolate the maximizing pairs
$(u_i,\log r(e^{u_i}))$. The interpolated pair has positive saving
by convexity of $D<0$. Its log saving strictly exceeds the
corresponding interpolation of $\log M(e^{u_i})$ by
\eqref{eq:difference}. Maximizing over $v$ at the interpolated $u$
preserves the strict inequality. Thus $u\mapsto\log M(e^u)$ is
strictly concave, and \eqref{eq:profile} gives its derivative as
$G(e^u)$. A differentiable concave function has a nonincreasing
derivative. Equality of the derivative at two points would make it
constant between them and the function affine there. Strict concavity
therefore makes $G(q)$ strictly decreasing. Its continuity follows
from \eqref{eq:outer} and smoothness of $r(q)$.

For any feasible pair with $S>0$ we have $S\le A(r)\le mr$ by
$A'(r)\le m$. Also $ar^{m+1}/(Bq)^m\le arC\le V<U\le 1$. It follows
that
\begin{equation}
 0<M(q)\le m\min\left\{1-q,
        \left(\frac{(Bq)^m}{a}\right)^{1/(m+1)}\right\}.
 \label{eq:endpoints}
\end{equation}
Thus $M$ extends continuously to zero at both endpoints and has
a positive maximum in the interior. At that maximum $G$ vanishes.
Its strict decrease gives a unique zero and the sign of $M'$ on either
side. The increasing change of variable $\gamma(q)$ and
\eqref{eq:profile} transfer these monotonicities to
$I_K(1/B,\gamma)$. Proposition~7 of \cite{brun-doncel} gives strict
decrease in $\alpha$ at fixed $\gamma$. Hence every extremal configuration
has the smallest feasible $\alpha=1/B$ and the ratio $\gamma_*$. The
threshold demand $x_*=(1-q_*)/q_*$, divided equally among users, attains
the value in \eqref{eq:main}.

\section{Computational methods}\label{sec:compute}

At rational $q\in(0,1)$, both $S_r$ and $S_q$ in \eqref{eq:saving}
are polynomials in $r$ over $\mathbb{Q}$. Count the roots of their
greatest common divisor in $(0,1-q)$ by a Sturm sequence after removing
any endpoint factors. If there is a common root there, it must be the
unique $r(q)$ and $G(q)=0$. Otherwise bisect the root of $S_r$ using
its opposite endpoint signs. Evaluate $S_q$ on the successive rational
brackets by interval Horner evaluation. This evaluation converges to the
nonzero $S_q(q,r(q))$ as the bracket shrinks, so its sign is eventually
certified. An exact inner midpoint root can be evaluated directly.
Because the prefactor in \eqref{eq:outer} is positive, this determines
the sign of $G(q)$ and certifies outer bisection from $(0,1)$.

For the value enclosure, let $[q_-,q_+]$ be an outer bracket.
A rational interval containing $M(q_-)$ comes from interval
evaluation of $S(q_-,r)$ on an inner bracket. The optimal $r_*$ is
feasible at $q_-$, so if $L_0$ bounds $|S_q|$ on
$[q_-,q_+]\times[0,1-q_-]$, then
\[
 M(q_-)\le M(q_*)\le M(q_-)+L_0(q_+-q_-).
\]
The upper bound follows by comparing $S(q_*,r_*)$ with $S(q_-,r_*)$.
The supplement computes $L_0$ from \eqref{eq:saving} and uses
\eqref{eq:main} to enclose the cost ratio and price of anarchy.
For $(m,K,N)=(2,5,10)$, this yields
\begin{align}
 0.286584768 &< q_* < 0.286584769,\nonumber\\
 0.063896838 &< \gamma_* < 0.063896839,\nonumber\\
 1.146167589 &< \PoA_2(5,10) < 1.146167590.
 \label{eq:example}
\end{align}
The supplement also checks the reduced stationary equations by exact
polynomial elimination for the 32 combinations of $m\in\{2,3\}$ and
$K,N\in\{2,3,5,10\}$.

The computations use symbolic and rational arithmetic, and the proof
in Section~\ref{sec:proof} establishes the result for all parameters.

\section*{Data and code availability}
The supplementary archive \texttt{supplement.zip} accompanying this preprint contains the exact-arithmetic verification programs, data certificates, and reproduction instructions.

\bibliographystyle{plainnat}
\begingroup
\raggedright
\bibliography{refs}
\endgroup
\end{document}